\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[letterpaper,margin=1.12in]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{24,67,109}
\usepackage[colorlinks=true,allcolors=linkblue,bookmarksnumbered=true,
 pdftitle={A rank-one probability-preserving transformation with simple Lebesgue spectrum},
 pdfauthor={Sohail Farhangi (submitting contributor)}]{hyperref}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\step}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{A rank-one probability-preserving transformation\\[2pt]
with simple Lebesgue spectrum}
\author{Sohail Farhangi {\normalsize (submitting contributor)}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We construct an invertible rank-one transformation with simple Lebesgue spectrum.
\end{abstract}

\noindent{\small\textit{2020 Mathematics Subject Classification.}
Primary 37A30. Secondary 37A40, 37A46, 42A05, 42A55.\par}
\smallskip
\noindent{\small\textit{Keywords.}
Rank one, simple Lebesgue spectrum, cutting and stacking,
generalized Riesz products, flat polynomials.\par}

\section{Introduction}

Can a transformation built from a single tower at each stage have
Lebesgue spectrum on the whole space of mean-zero functions?
The single tower gives a reason to expect spectral multiplicity one.
Indeed, one function, the indicator of the base, generates all the
levels of that tower by translation. The same description suggests a
possible obstruction to Lebesgue spectrum. At the next stage the tower
is repeated many times, and the positions of the repetitions enter
directly into the correlations of every earlier level.

We show that one can arrange these repetitions to obtain simple
Lebesgue spectrum. In particular, the answer to the singularity
question posed explicitly by Choksi and Nadkarni
\cite[Remark 6]{CN} is negative even in finite measure.

Let $m$ be normalized Haar measure on the unit circle $\T$. For an
invertible measure-preserving transformation $T$ of $(X,\mu)$ write
$U_Tf=f\circ T^{-1}$ on complex $L^2(X,\mu)$. On a probability space
write $L^2_0$ for the orthogonal complement of the constants.

\begin{thm}\label{main}
There exists an invertible, ergodic, rank-one transformation $T$ of
a nonatomic standard probability space $(X,\mu)$ such that
\[
 U_T\big|_{L^2_0(X,\mu)}\ \simeq\ M_z\quad\text{on }L^2(\T,m),
 \qquad (M_z g)(z)=zg(z).
\]
Equivalently, there is an $f\in L^2_0(X,\mu)$ for which
$\{U_T^k f:k\in\Z\}$ is an orthonormal basis of $L^2_0(X,\mu)$.
\end{thm}

The equivalence follows by taking the inverse image of the constant
function $1$ in the circle model, or by sending the indicated basis
to the characters $z^k$. On the full $L^2$ space the maximal spectral
type is equivalent to $m+\delta_1$, with multiplicity one. The atom
at $1$ will play a role in the proof.

\subsection{Simple spectrum and the rank-one question}
Rokhlin asked in 1949 whether an ergodic automorphism could have
Lebesgue spectrum of multiplicity one, or even of finite multiplicity
\cite[\S4, no.~7, p.~107]{Rok}. The multiplicity-one question on a
probability space is usually called Banach's problem. Ulam's historical
formulation, attributed to Banach, concerns the real line
\cite[\S6, p.~76]{Ulam}. We use the probability-space formulation
in Theorem~\ref{main} and treat infinite measure separately in
Theorem~\ref{infinite}.

Several distinctions matter here. Mathew and Nadkarni \cite{MN}
constructed an example with a Lebesgue \emph{component} of multiplicity
two. Guenais \cite{Gue} related the spectral problem for Morse cocycles
to flat polynomials and obtained simple spectrum of mixed discrete and
Haar type for a countable abelian group action. In continuous time,
Prikhod'ko \cite{Pri} studied rank-one flows with simple Lebesgue
spectrum. Even a single copy of the regular representation of $\R$
becomes countably many copies of the bilateral shift under restriction
to $\Z$, as is seen by decomposing the frequency line into translates
of $[0,1)$.

For a single probability-preserving transformation, the recent preprint
\cite[Theorem 1.1]{torus} gives simple Lebesgue spectrum on $L^2_0$
for a smooth volume-preserving diffeomorphism of the three-torus.
Our additional requirement is geometric. A transformation has
\emph{rank one} if it admits towers
\[
 B_n,\,TB_n,\,\ldots,\,T^{h_n-1}B_n
\]
of pairwise disjoint levels such that every finite-measure set can be
approximated in measure by unions of levels of the $n$th tower as
$n\to\infty$. Rank one implies simple spectrum
\cite{Bax,Fer}, whereas del Junco \cite{DJ} showed that the converse
fails. Thus the spectral conclusion of \cite{torus} alone does not
answer the rank-one question.

\subsection{Evidence for singularity}
In a rank-one construction by cutting and stacking one cuts a tower
of height $h$ into $N$ equal subcolumns, adds extra levels called
\emph{spacers}, and stacks the resulting columns. If the copies of the
old tower begin at heights $a_0,\ldots,a_{N-1}$, the polynomial
associated with this stage is
\begin{equation}\label{stagepoly}
 P(z)=N^{-1/2}\sum_{j=0}^{N-1}z^{a_j}.
\end{equation}
The squared moduli of these polynomials form the factors of a
generalized Riesz product. Host, M\'ela and Parreau
\cite[\S4.4]{HMP} developed this representation for towers over the
dyadic odometer. Choksi and Nadkarni \cite[\S2]{CN} gave the
rank-one spectral formula up to possible point masses.
We recall the formula for each tower base in Section~\ref{sec:towers}
and account for the point masses directly.

Singularity holds in several rather different regimes. Ornstein
\cite[\S3]{Orn} used random displacements of subcolumns to construct
mixing rank-one transformations. Bourgain \cite{Bou} proved almost
sure singularity in Ornstein's model, and el Abdalaoui, Parreau and
Prikhod'ko \cite[Theorem 3.1]{EPP} extended the argument to more general
laws for the displacements. Klemes \cite{Kle} established singularity
for the staircase transformation considered in \cite{CN}.
Klemes and Reinhold \cite{KR} proved that singularity follows from
$\sum_n N_n^{-2}=\infty$, where $N_n$ is the number of subcolumns at
stage $n$, independently of the spacer choices. Other deterministic
criteria exploit lacunarity of the spacers \cite{Elac} or long runs of
equal spacer counts under a growth condition \cite[Theorem 1]{AH}.

The positions we use have the familiar form
\[
 a_j=j(h+M)+b_j-b_0,\qquad 0\le b_j<M .
\]
The number of cuts may be arbitrarily large once the required accuracy
is fixed. What matters is the dependence among the $b_j$. All the
offsets at one stage are read from a common function along finitely
many quadratic paths. A single translation of those paths suffices to
choose the entire list.

\subsection{Flat polynomials and the constraint of finite measure}
For $N\ge2$ put
\begin{equation}\label{beta}
 \beta_N=\sup_{0\le k_1<\cdots<k_N}
 \left\|N^{-1/2}\sum_{j=1}^N z^{k_j}\right\|_{L^1(m)},
 \qquad k_j\in\Z .
\end{equation}
Bourgain \cite[Appendix]{Bou} asked whether $\sup_{N\ge2}\beta_N<1$
and proved the upper bound $1-c(\log N)/N$ for $\beta_N$ with an
absolute $c>0$. The estimate of Karatsuba \cite{Kar} gives a lower
bound of $1/\sqrt2$ for the supremum, as explained by Aistleitner
\cite{Ais}. Aistleitner obtained $\sqrt{\pi}/2$ using lacunary
frequencies. Choi and Erd\'elyi \cite[Corollaries 2.3--2.4]{CE}
obtained this bound for the lower limit and treated other exponents.
We obtain $\lim_{N\to\infty}\beta_N=1$ with control of the positions
of the frequencies as well (Corollary~\ref{cor:flat}).

For $\|P\|_2=1$ the identity
\[
 \big\||P|-1\big\|_2^2=2(1-\|P\|_1)
\]
explains the connection with flatness. A polynomial with coefficients
in $\{0,1\}$ is an idempotent under convolution on the circle. We call
its $L^2$ normalization a \emph{normalized idempotent}.
The relation between flatness and the absolutely continuous part of
generalized Riesz products was developed by el Abdalaoui and Nadkarni
\cite[\S6]{EN}. In particular, their Theorem~6.6 in the preprint
version uses a subsequence and dilations to separate the factors.
In \cite[Theorems 2.1--2.2]{EA1} and \cite[\S\S2, 4]{EA2},
el Abdalaoui proposes a construction using Singer sets for idempotent
flatness and simple Lebesgue spectrum in infinite measure. Our argument
is independent of those claims.

To see the finite-measure restriction, suppose a stage has height $h$
and the next tower has height $h'$. The tower measure is multiplied
by $h'/(Nh)$. A dilation that spreads the frequencies of a flat
polynomial far apart preserves its $L^1$ norm but can make this ratio
large. In our construction $h'=N(h+M)$, so the relative increase is
$M/h$. We can choose $M$ in terms of the desired error alone and
then take as many cuts as necessary. This will make the relative
increases summable.

\subsection{Two features of the proof}
There is a second obstacle even after the spacers have been controlled.
For a fixed tower base the densities $\prod_{j=s}^{n-1}|P_j|^2$ can
converge almost everywhere to a strictly positive function while mass
concentrates on sets of vanishing Haar measure. In fact some mass
\emph{must} concentrate, because the indicator of the base has nonzero
mean. We instead study the difference of two consecutive levels. Its
spectral measure contains the factor $|1-z|^2$. We prove that the
densities with this factor converge in $L^1$. This rules out singular
mass everywhere except at the eigenvalue of the constants.

The analytic ingredient is a way of choosing one monomial $z^{b_j}$
at each position $j$. Its origins lie in constructions of flat
polynomials with unimodular coefficients \cite{Kah,BB} and real signs
\cite{BBMST,OAI,Ultra}. A connection between sign polynomials and
Morse sequences was established by Downarowicz and Lacroix \cite{DL}.
For instance, \cite[Corollary 8.2]{OAI} obtains a binary Morse shift
with simple spectrum and a coordinate function whose spectral measure
has an $L^2$ density. For the present problem the allowed coefficients
in \eqref{stagepoly} are all positive. In particular $P(1)=\sqrt N$,
so a uniform upper bound near one can only be imposed on an
\emph{approximating} polynomial.

We adapt the signed interval packing, Fourier coefficient spreading
and quadratic sampling of \cite[\S\S3--5]{OAI}. The principal change
is to attach a monomial in a second variable to each Fourier mode.
This permits the choice of an offset in place of a sign. We center
the polynomials encoding these choices in a particular order so that
the discarded coefficients decrease. Multiplication by $1-z$ takes
their successive differences. The same factor that removes the
constant eigenfunction therefore controls the error in the finite
construction.

Section~\ref{sec:estimate} states the finite estimate and derives
the assertion about $\beta_N$. Section~\ref{sec:towers} deduces both
dynamical results. Section~\ref{sec:labels} constructs the polynomials
encoding the offsets and reduces the estimate to a sampling lemma.
Section~\ref{sec:sampling} proves that lemma. We give a proof of the
geometric packing result in Appendix~\ref{sec:packing}.

\paragraph{Provenance.}
The submitting contributor posed the rank-one singularity question.
OpenAI Codex developed the construction and proofs, researched the
references and wrote the manuscript. The checks performed with Codex
were not a formal verification.

\section{A finite estimate for tower polynomials}\label{sec:estimate}

We identify $\T$ with $\R/\Z$ by $z=\ee(t)=\exp(2\pi i t)$.
All torus measures are normalized Haar measures, and unqualified
function norms are taken with respect to these measures. We use the
Fourier convention $\widehat g(k)=\int_0^1g(t)\ee(-kt)\dd t$ and take
inner products linear in their first argument.

Suppose that the current height is $h$. Every earlier tower base is a
union of levels of this tower. A linear combination of those levels can
be represented by a polynomial $Q$ of degree at most $h-1$. The
following estimate is uniform over all such $Q$. In particular, it does
not incur a factor of $\|Q\|_\infty$, which can be very large.

\begin{prop}[Approximation with prescribed spacing]\label{finite}
Let $0<p\le1/4$ and $M=\lceil p^{-2}\rceil$. For all sufficiently
large integers $N$, there exist integers $0\le b_0,\ldots,b_{N-1}<M$
with the following property. For every integer $h\ge1$, put $L=h+M$ and
\begin{equation}\label{offsetP}
 P(z)=\frac1{\sqrt N}\sum_{j=0}^{N-1}z^{jL+b_j-b_0}.
\end{equation}
There is a Laurent polynomial $V$ such that $\|V\|_\infty\le1+p$,
\begin{equation}\label{errors}
 \|P-V\|_2\le 8\sqrt p,\qquad
 \|(1-z)Q(P-V)\|_2\le 8\sqrt p\,\|Q\|_2
\end{equation}
for every analytic polynomial $Q$ of degree at most $h-1$.
\end{prop}

Here and below an analytic polynomial has only nonnegative powers.
The offsets are chosen before $h$, while $P$ and $V$ depend on $h$.
Consecutive exponents of $P$ differ by at least $h+1$. In particular
$\|P\|_2=1$. We prove the proposition in
Sections~\ref{sec:labels} and~\ref{sec:sampling}.

\begin{lem}[Comparison at equal mass]\label{lem:compare}
Let $P,V$ be Laurent polynomials, $\|V\|_\infty\le1+p$ with $p\ge0$,
and $A\in L^2(m)$ with $\|AP\|_2=\|A\|_2$. Then
\begin{equation}\label{pos}
 \big\||AP|^2-|A|^2\big\|_1
 \le 2(2+p)\|A\|_2\|A(P-V)\|_2+2(2p+p^2)\|A\|_2^2 .
\end{equation}
\end{lem}
\begin{proof}
The integral of $|AP|^2-|A|^2$ is zero, so the left side is twice
the integral of its positive part. Pointwise we have
\[
 (|AP|^2-|A|^2)_+
 \le \big||AP|^2-|AV|^2\big|+(2p+p^2)|A|^2.
\]
The first term has integral at most
$(\|AP\|_2+\|AV\|_2)\|A(P-V)\|_2$ by Cauchy--Schwarz.
The assumptions bound the sum of these two norms by $(2+p)\|A\|_2$.
\end{proof}

\begin{cor}[The extremal problem for idempotents]\label{cor:flat}
For $\beta_N$ as in \eqref{beta}, $\lim_{N\to\infty}\beta_N=1$.
More precisely, for every $\eps>0$ there is a finite $M$ such that,
for every sufficiently large $N$, a single choice of offsets in
\eqref{offsetP} gives $\||P|^2-1\|_1<\eps$ simultaneously for all
integers $h\ge1$.
\end{cor}
\begin{proof}
Take $A=1$ in Lemma~\ref{lem:compare}. By \eqref{errors} we have
$\||P|^2-1\|_1\le16(2+p)\sqrt p+2(2p+p^2)$. Choose $p$ small
enough and then apply Proposition~\ref{finite}. Since
$\big||P|-1\big|\le\big||P|^2-1\big|$, we get
$1-\eps\le\|P\|_1\le\beta_N\le1$ for every sufficiently large $N$.
\end{proof}

\section{The transformation and its spectral measures}\label{sec:towers}

\subsection{The spacer rule}
Start with a tower of height $h_1=2$. At stage $n\ge1$ use
Proposition~\ref{finite} with
\[
 p_n=4^{-n},\qquad M_n=16^n,\qquad h=h_n,\qquad
 N=N_n\ge\max(32,2^n),
\]
taking $N_n$ large enough for the proposition. In particular,
$\sum_n N_n^{-2}<\infty$, as is necessary by \cite{KR}.
Write $L_n=h_n+M_n$ and denote the two polynomials by $P_n,V_n$.

Cut the tower into $N_n$ subcolumns of equal width. Suppressing the
stage index on the offsets, set $b_{N_n}=b_0$. Above subcolumn $j$
place
\[
 s_{n,j}=M_n+b_{j+1}-b_j\qquad (0\le j<N_n)
\]
spacers. Stack in order from $0$ to $N_n-1$, including the spacers
above the last subcolumn. Each $s_{n,j}$ lies in $[1,2M_n-1]$.
Telescoping shows that the $j$th copy begins at
\[
 a_{n,j}=\sum_{i<j}(h_n+s_{n,i})=jL_n+b_j-b_0
 \quad\text{and}\quad h_{n+1}=N_n L_n.
\]
The convention at the last subcolumn makes the total spacer count
$N_nM_n$ independent of the choices of offsets.

If $w_n$ denotes the level width then $w_{n+1}=w_n/N_n$, so
\[
 \frac{h_{n+1}w_{n+1}}{h_n w_n}=1+\frac{M_n}{h_n}.
\]
The series $\sum_n M_n/h_n$ converges because
$h_n\ge2\cdot32^{n-1}$. Thus the tower measures increase to a finite
limit, even though there is no upper bound on the number of cuts.

Realize the levels as half-open intervals. Append the spacers as new
intervals to the right of the part already used, and map each level
to its successor by translation. Each step extends the previous
partial map and its inverse. The towers exhaust the resulting interval,
and the widths of the top and bottom levels tend to zero. Thus the
partial maps define an invertible length-preserving transformation
modulo null sets. Normalize length to a probability measure $\mu$.
The level intervals have vanishing mesh, and their union has measure
tending to one. Approximation first by finite unions of intervals
and then by tower levels proves rank one.

\subsection{The spectral measure of a base}
Let $U=U_T$. For $f\in L^2(X,\mu)$ let $\sigma_f$ denote its spectral
measure, characterized by
\[
 \int_\T z^k\dd\sigma_f=\langle U^kf,f\rangle\qquad(k\in\Z).
\]
Write $B_n$ for the base, $f_n=\one_{B_n}/\sqrt{\mu(B_n)}$ and
$\sigma_n=\sigma_{f_n}$. The cutting rule gives the disjoint union
$B_n=\bigsqcup_{j=0}^{N_n-1}T^{a_{n,j}}B_{n+1}$. Consequently
\[
 f_n=N_n^{-1/2}\sum_{j=0}^{N_n-1} U^{a_{n,j}}f_{n+1}
     =P_n(U)f_{n+1}.
\]
For $s\le n$ put
\[
 Q_{s,n}=\prod_{j=s}^{n-1}P_j,\qquad D_{s,n}=\prod_{j=s}^{n-1}N_j ,
\]
with both empty products equal to one. Iteration gives
\begin{equation}\label{copy}
 f_s=Q_{s,n}(U)f_n,\qquad
 \sigma_s=|Q_{s,n}|^2\sigma_n,\qquad
 \deg Q_{s,n}\le h_n-h_s,\quad \|Q_{s,n}\|_2=1.
\end{equation}
Indeed, the exponents of $Q_{s,n}$ are the starting positions of the
$D_{s,n}$ disjoint copies of the $s$th tower in the $n$th tower,
each with coefficient $D_{s,n}^{-1/2}$. In particular any two
distinct exponents differ by at least $h_s$.

We recall the weak convergence argument of Choksi and Nadkarni
\cite[\S2]{CN}. For fixed $s$,
\begin{equation}\label{weak}
 |Q_{s,n}|^2m\ \longrightarrow\ \sigma_s\quad\text{weakly as }n\to\infty.
\end{equation}
The moments of $\sigma_n$ agree with those of $m$ for $|k|<h_n$,
by disjointness of the tower levels. To test \eqref{weak} against
$z^k$, expand $z^k|Q_{s,n}|^2$ and compare its integrals under
$\sigma_n$ and $m$. A pair of exponents $u,v$ can contribute to the
difference only if $|k+u-v|\ge h_n$. Such a pair lies within $|k|$
of opposite ends of $[0,h_n-1]$. There are at most $2(|k|+1)^2$
such pairs and each contributes at most $D_{s,n}^{-1}$. This tends
to zero for fixed $k$, proving the claim by trigonometric approximation.

\subsection{Why one takes a difference of adjacent levels}
We first show that the limiting measure dominates a measure equivalent
to $m$. Applying Lemma~\ref{lem:compare} with $A=1$ at each stage gives
\[
 \sum_n\big\||P_n|^2-1\big\|_1\le C\sum_n\sqrt{p_n}<\infty.
\]
Thus $\sum_n\big||P_n(z)|^2-1\big|<\infty$ almost everywhere.
The union of the zero sets of the $P_n$ is countable. Off this union
and the exceptional null set, the product converges to a strictly
positive finite number. In particular, for each $s$,
\begin{equation}\label{ae}
 |Q_{s,n}(z)|^2\ \longrightarrow\ F_s(z)\in(0,\infty)
 \qquad\text{for }m\text{-almost every }z .
\end{equation}
Fatou's lemma applied to nonnegative continuous test functions in
\eqref{weak} gives $\sigma_s\ge F_s m$.

The inequality cannot be equality, since the projection of $f_s$
onto the constant functions has squared norm $\mu(B_s)>0$.
In particular the unweighted densities in \eqref{weak} cannot
converge in $L^1(m)$. To identify all the missing mass, consider
\[
 (I-U)f_s=\frac{\one_{B_s}-\one_{TB_s}}{\sqrt{\mu(B_s)}}.
\]
Its spectral measure is $|1-z|^2\sigma_s$. Define
$W_{s,n}=|1-z|^2|Q_{s,n}|^2$ and take $A=(1-z)Q_{s,n}$ in
Lemma~\ref{lem:compare}. The exponents of $Q_{s,n}$ are separated
by at least $h_s\ge2$, so $Q_{s,n}$ and $zQ_{s,n}$ are orthogonal.
Applying this at $n$ and $n+1$ gives
\[
 \|A\|_2^2=\|AP_n\|_2^2=2.
\]
By \eqref{copy}, $\deg Q_{s,n}\le h_n-1$. It follows from the
second bound in \eqref{errors} that
$\|A(P_n-V_n)\|_2\le8\sqrt{p_n}$, independently of $s$ and $h_n$.
We conclude that
\begin{equation}\label{weighted}
 \sum_{n=s}^\infty \|W_{s,n+1}-W_{s,n}\|_1
 \le C\sum_{n=s}^\infty\sqrt{p_n}<\infty .
\end{equation}
The $L^1$ limit is $|1-z|^2 F_s$ by \eqref{ae}. The weak limit of
the measures is $|1-z|^2\sigma_s$ by \eqref{weak}. Comparing the two
limits and dividing away from $1$ gives
\begin{equation}\label{decomposition}
 \sigma_s=F_s m+c_s\delta_1,\qquad c_s\ge\mu(B_s)>0 .
\end{equation}

\subsection{Cyclicity and the atom at one}
Denote by $\mathcal H_s$ the closed span of $U^kf_s$ for $k\in\Z$.
Certainly $\mathcal H_s\subseteq\mathcal H_{s+1}$. In the cyclic
representation of $\mathcal H_{s+1}$ on $L^2(\sigma_{s+1})$ the vector
$f_s$ corresponds to $P_s$. By \eqref{decomposition} this polynomial
is nonzero $\sigma_{s+1}$-almost everywhere, since it has finitely
many zeros and $P_s(1)=\sqrt{N_s}$. Multiplication by $P_s$ is
therefore a unitary map from $L^2(|P_s|^2\sigma_{s+1})$ onto
$L^2(\sigma_{s+1})$. Laurent polynomials are dense in the domain,
so the translates of $P_s$ span the target. Thus
$\mathcal H_s=\mathcal H_{s+1}$.

This common closed space contains every tower level indicator.
It equals $L^2(X,\mu)$ by the rank-one approximation property.
In particular $f_1$ is cyclic, and the eigenspace at $1$ consists
exactly of the constants. This proves ergodicity and gives
$c_s=\mu(B_s)$ in \eqref{decomposition}. On removing this atom, the
cyclic representation is multiplication by $z$ on $L^2(F_1m)$.
Multiplication by $\sqrt{F_1}$ identifies this representation with
$M_z$ on $L^2(m)$, by positivity in \eqref{ae}. This proves
Theorem~\ref{main} assuming Proposition~\ref{finite}.

\subsection{The infinite-measure variant}
For comparison, el Abdalaoui's proposed construction in
\cite[\S4]{EA2} concerns infinite measure. The finite estimate
above gives a direct argument in that setting as well, using only
its first inequality.

\begin{thm}\label{infinite}
There is a conservative, ergodic, rank-one transformation of a nonatomic
infinite $\sigma$-finite measure space whose Koopman operator on all of
$L^2$ is unitarily equivalent to $M_z$ on $L^2(\T,m)$.
\end{thm}
\begin{proof}
Use the same stacking rule, starting with $h_1=2$. Once $h_n$ is known,
choose
\[
 p_n=4^{-n}/h_n,\qquad M_n=\lceil p_n^{-2}\rceil,\qquad N_n\ge 32
\]
with $N_n$ sufficiently large for Proposition~\ref{finite}.
Now $M_n/h_n\ge1$, so the towers exhaust an interval of infinite length.
Their widths tend to zero, and the levels approximate every finite-measure
set by unions of levels. The map and its inverse are defined almost
everywhere as before, since each point eventually enters a tower and
the exceptional top and bottom levels have widths tending to zero.

For ergodicity, an invariant set has the same relative measure in every
level of a given tower. This ratio is unchanged at the next stage
because each old level is a union of new levels. The common ratio must
be zero or one by differentiation on intervals of shrinking length.
For conservativity, every positive-measure set occupies more than half
of some level, again by differentiation. On cutting that level, two
distinct pieces have relative densities with sum greater than one,
since the mean of these pair sums is twice the original density. A
positive iterate takes the earlier piece onto the later one, giving
a return of positive measure.

Equations \eqref{copy} and \eqref{weak} still hold, as does the
positive almost-everywhere limit \eqref{ae}. Moreover
$\|Q_{s,n}\|_\infty\le\sqrt{h_n}$ by its degree and unit norm. Thus
\[
 \|Q_{s,n}(P_n-V_n)\|_2\le8\sqrt{h_np_n}=8\cdot 2^{-n}.
\]
Taking $A=Q_{s,n}$ in \eqref{pos} now gives $L^1$ convergence of the
unweighted products $|Q_{s,n}|^2$. Hence $\sigma_s=F_s m$ for every
$s$. The same cyclicity argument applies, now with no atom at $1$.
\end{proof}

\section{Encoding the offsets by monomials}\label{sec:labels}

We now turn to Proposition~\ref{finite}. After removing the common shift $-b_0$
in \eqref{offsetP}, each exponent has the form $jL+b_j$. We give
the two summands independent variables and seek polynomials $r_j$
for which
\[
 \frac1{\sqrt N}\sum_{j=0}^{N-1}\ee(jt)r_j(z)
\]
is bounded by $1+p$ on the two-dimensional torus, with $r_j(z)$ close
on average to a single monomial $z^{b_j}$. Only at the end do we set
$\ee(t)=z^L$. This order of choices explains why the same offsets
work for every tower height.

\subsection{The norm dictated by the tower}
Let $\mathcal P_M$ consist of the polynomials
$r(z)=\sum_{i=0}^{M-1}r_i z^i$. On this space use the norm
\[
 \|r\|_*=\big(\|r\|_2^2+\|(1-z)r\|_\infty^2\big)^{1/2}.
\]
The first term controls the error for a single subcolumn. The
second controls its effect on all earlier products by
$\|(1-z)Qr\|_2\le\|Q\|_2\|(1-z)r\|_\infty$. Two useful elementary
bounds are
\begin{equation}\label{norms}
 \|r\|_*\le\sqrt5\sum_i|r_i|,\qquad
 \|r\|_*^2\le(1+4M)\|r\|_2^2 .
\end{equation}
Both follow from $\|r\|_\infty\le\sum_i|r_i|\le\sqrt M\|r\|_2$.

The next lemma converts a single function on an auxiliary torus
into the desired list of $N$ polynomials. The important feature of
the input is that at any fixed Fourier frequency in $y$, the
coefficient as a function of $z$ is a scalar times \emph{one}
monomial. We call its exponent the label of that frequency.

\begin{lem}[Sampling with a label on each frequency]\label{sample}
Suppose a $\mathcal P_M$-valued trigonometric polynomial on $\T^d$
has the form
\begin{equation}\label{input}
 Y(y,z)=\sum_{s\in S}c_s\ee(s\cdot y)z^{\ell(s)},\qquad
 0\le\ell(s)<M,\qquad \sum_{s\in S}|c_s|^2\le1.
\end{equation}
Here the labels are integers, $S=-S$ is a finite subset of
$\Z^d\setminus\{0\}$,
$c_{-s}=\overline{c_s}\ne0$, and $\ell(-s)=\ell(s)$.
Assume that $S$ contains at least two pairs and that distinct pairs
are nonparallel, meaning that no vector from one pair is a real
multiple of a vector from another. Let $b:\T^d\to\{0,\ldots,M-1\}$ be measurable.
Given $\eta>0$, for all sufficiently large $N$ one can find
$r_j\in\mathcal P_M$ and $b_j\in\{0,\ldots,M-1\}$, $0\le j<N$, with
\begin{align}
 &\sup_{t,\,|z|=1}\left|\frac1{\sqrt N}
       \sum_{j=0}^{N-1}\ee(jt)r_j(z)\right|\le1+\eta,\label{sample1}\\
 &\left(\frac1N\sum_{j=0}^{N-1}\|z^{b_j}-r_j\|_*^2\right)^{1/2}
 \le\left(\int_{\T^d}\|z^{b(y)}-Y(y,z)\|_*^2\dd y\right)^{1/2}
       +\eta. \label{sample2}
\end{align}
\end{lem}

We prove Lemma~\ref{sample} in Section~\ref{sec:sampling}.
First we construct its input $Y$. There are two competing conditions.
We want $Y$ close to a monomial for most $y$, yet its constant
Fourier coefficient in $y$ has to vanish.

\subsection{A polynomial model for the first success}
Consider $M$ independent trials, each with probability $p$ of success.
If $u^{(i)}$ is the indicator of success in trial $i$, then
\[
 u^{(i)}\prod_{a<i}(1-u^{(a)})
\]
indicates that the first success occurred at $i$. Using these indicators
as coefficients produces exactly one monomial unless every trial fails.
We replace the indicators by trigonometric polynomials and center only
the last factor $u^{(i)}$ in each coefficient. The order of the trials
will make the centering error small after differencing.

\step{Approximating one Bernoulli trial}
A biased version of the recursion in
\cite[proof of Proposition 4.1]{OAI} gives a polynomial with the
desired Fourier support. Start at $u_0=p$ and at each step introduce
an independent uniform circle coordinate $x_{k+1}$. Set
\begin{equation}\label{mart}
 u_{k+1}=u_k+u_k(1-u_k)\cos(2\pi x_{k+1}).
\end{equation}
Conditional on $u_k$, the extreme values are $u_k^2$ and $1-(1-u_k)^2$.
Thus $0\le u_k\le1$ and $\E u_k=p$. Squaring the recursion and
integrating first in the new variable gives
\[
 \E u_{k+1}^2-\E u_k^2
 =\tfrac12\E[u_k^2(1-u_k)^2]\ge\tfrac12(p-\E u_k^2)^2.
\]
Since $\E u_k^2\le p$, these second moments increase to $p$.
Equivalently, $\E[u_k(1-u_k)]\to0$. We also have exact control of
the frequencies. Each new term in \eqref{mart} has last coordinate
$1$ or $-1$, while the old terms acquire a final zero. It follows
inductively that the last nonzero coordinate of every nonconstant
frequency is $1$ or $-1$.

\step{Selecting an offset}
Take $M$ copies $u^{(i)}$ of $u_K$ on consecutive disjoint blocks
of $K$ variables, $0\le i<M$. Denote the full set of coordinates by
$y\in\T^{KM}$. Define
\[
 R_i=\prod_{a<i}(1-u^{(a)})\quad(0\le i\le M),\qquad
 X_i=R_i u^{(i)}=R_i-R_{i+1}\quad(0\le i<M).
\]
Then $X_i\ge0$ and $\sum_iX_i=1-R_M\le1$. Independence gives
\[
 \E\sum_i X_i^2
 =\E[u_K^2]\sum_{i=0}^{M-1}\big(\E[(1-u_K)^2]\big)^i
 \ \longrightarrow\ p\sum_{i=0}^{M-1}(1-p)^i=1-(1-p)^M .
\]
We have $(1-p)^M\le e^{-1/p}\le p^2$ since $M=\lceil p^{-2}\rceil$
and $0<p\le1/4$. Hence we can fix $K\ge1$ so large that
$1-\E\sum_i X_i^2\le2p^2$.

Write $X(y,z)=\sum_i X_i(y)z^i$, and choose $b(y)$ to be the least
index where $X_i(y)$ attains its maximum. Denote the sum of absolute
values of coefficients by $\|\cdot\|_{\ell^1}$. Since
$\sum_i X_i^2\le\max_i X_i$, we have
\[
 \|z^{b(y)}-X\|_{\ell^1}
 =1-X_{b(y)}+\sum_{i\ne b(y)}X_i
 \le 2\big(1-\textstyle\sum_i X_i^2\big).
\]
As $0\le 1-\sum_i X_i^2\le1$, the first inequality in \eqref{norms}
gives $\E\|z^{b(y)}-X\|_*^2\le40p^2$.

\step{Centering without losing the weighted estimate}
Write $X=Y+D$ with coefficients
\[
 Y_i=R_i(u^{(i)}-p),\qquad D_i=pR_i .
\]
The cost in $L^2$ is small because $R_i^2\le R_i$ and
$\E R_i=(1-p)^i$. In fact
$\E\|D\|_2^2\le p^2\sum_{i=0}^{M-1}(1-p)^i\le p$.
At $z=1$ the sum of the $D_i$ can be large, but for each $y$ their
values decrease from $p$ to a nonnegative number. Consequently
\[
 (1-z)D=D_0+\sum_{i=1}^{M-1}(D_i-D_{i-1})z^i-D_{M-1}z^M,
 \qquad \|(1-z)D\|_\infty\le2p .
\]
This is the point of the first-success construction. It gives
\begin{equation}\label{inputcost}
 \left(\E\|z^{b(y)}-Y\|_*^2\right)^{1/2}
 \le\sqrt{40}\,p+\sqrt{p+4p^2}.
\end{equation}

\step{Verifying the Fourier hypotheses}
Every frequency of $Y_i$ has last nonzero block $i$, because
$u^{(i)}-p$ has zero mean on that block and $R_i$ depends only on
earlier blocks. Thus its label is uniquely determined. Its last
nonzero coordinate is $\pm1$, so proportional frequencies are equal
or opposite. The $Y_i$ are real, which gives the required conjugacy
of the coefficients. Each block contributes a nonzero frequency.
Finally, independence and Parseval give
\[
 \sum_s|c_s|^2=\E\sum_i |Y_i|^2
 =\sum_i\E[R_i^2]\,(\E[u_K^2]-p^2)\le\E\sum_iX_i^2\le1.
\]
We can now apply Lemma~\ref{sample}.

\subsection{The separation of consecutive subcolumns}
\begin{proof}[Proof of Proposition~\ref{finite} from Lemma~\ref{sample}]
Apply the lemma with $\eta=p$ to the function $Y$ just constructed.
It gives $b_j,r_j$ for all sufficiently large $N$. Now let $h\ge1$
be arbitrary, set $L=h+M$, and put $d_j=z^{b_j}-r_j$ and
\[
 V(z)=z^{-b_0}\frac1{\sqrt N}\sum_{j=0}^{N-1} z^{jL}r_j(z).
\]
Equation \eqref{sample1} at $\ee(t)=z^L$ bounds $V$. By
\eqref{inputcost} and \eqref{sample2}, the root mean square of
$\|d_j\|_*$ is at most $\sqrt{40}\,p+\sqrt{p+4p^2}+p\le8\sqrt p$.

After undoing the common monomial shift, the terms $z^{jL}d_j$ have
disjoint coefficient supports. This remains true of
$z^{jL}(1-z)Qd_j$ since
\[
 \deg((1-z)Qd_j)\le1+(h-1)+(M-1)=L-1 .
\]
Consequently Parseval gives $\|P-V\|_2^2=N^{-1}\sum_j\|d_j\|_2^2$
and
\[
 \|(1-z)Q(P-V)\|_2^2
 =\frac1N\sum_j\|(1-z)Qd_j\|_2^2
 \le\|Q\|_2^2\,\frac1N\sum_j\|(1-z)d_j\|_\infty^2 .
\]
These are the two asserted bounds.
\end{proof}

\section{Sampling the labelled polynomial}\label{sec:sampling}

We now prove Lemma~\ref{sample}. There are two requirements on the
sampled values. They should remain close on average to the prescribed
monomials, and their normalized Fourier sum must have modulus at most
$1+\eta$ everywhere. We arrange the uniform bound first. The construction will leave an
arbitrary translation in the sampling rule. Averaging in this
translation then preserves the mean square approximation.

\subsection{The contribution of a single frequency}
Divide the parameter interval $[0,1)$ into $H$ equal pieces. On each
piece we will evaluate a polynomial along a quadratic path. The
following calculation explains how the quadratic term determines
the length of the arc occupied by each frequency. Write $I(t,w)$ for
the closed arc of length $w$ centered at $t$ modulo one.

\begin{lem}[Quadratic sums on an interval]\label{quad}
Let $J$ be an open interval of length $1/H$ centered at $c$, and let
$0\le\chi\le1$ be smooth and compactly supported in $J$.
Fix $\lambda\ne0$ with $|\lambda|/H<1$ and $\xi\in\R$. Define
\[
 S_N(t)=\frac1{\sqrt N}\sum_{j\in\Z}\chi(j/N)
 \ee\left(j(t+\xi)+\frac{N\lambda}{2}(j/N-c)^2\right).
\]
Then $|S_N(t)|^2$ tends uniformly to the density on $\T$ obtained by
pushing $\chi(x)^2\dd x$ forward by $x\mapsto-\xi-\lambda(x-c)$
modulo one. This density is supported in $I(-\xi,|\lambda|/H)$
and bounded by $1/|\lambda|$.
\end{lem}
\begin{proof}
For fixed $k\in\Z$, the Fourier coefficient of $|S_N|^2$ at $k$ is
\[
 \frac1N\sum_j \chi(j/N)\chi((j-k)/N)
 \ee\left(k\xi+\lambda k(j/N-c)-\frac{\lambda k^2}{2N}\right).
\]
It tends by Riemann summation to
$\int\chi(x)^2\ee(k(\xi+\lambda(x-c)))\dd x$, as asserted.
For $k\ne0$ the sum vanishes unless $|k|<N/H$. In the latter range
$|1-\ee(\lambda k/N)|\ge c_\lambda |k|/N$ for a fixed positive
constant, since $|\lambda|/H<1$. Put $A_j=\chi(j/N)\chi((j-k)/N)$.
Multiplying the sum by $(1-\ee(\lambda k/N))^2$ replaces $A_j$
by $A_j-2A_{j-1}+A_{j-2}$. The function
$\chi(x)\chi(x-k/N)$ has uniformly bounded second derivative, so
each such difference is $O(N^{-2})$ and only $O(N)$ are nonzero.
It follows that
\[
 \left|\widehat{|S_N|^2}(k)\right|\le
 \frac{C}{N^2|1-\ee(\lambda k/N)|^2}\le\frac{C'}{k^2}.
\]
This summable majorant upgrades coefficientwise convergence to
uniform convergence by Fourier inversion. The interval maps injectively to
the circle, which gives the support and height estimates.
\end{proof}

Suppose a Fourier mode has coefficient $C_a z^{\ell_a}$ and frequency
vector $a$. If the linear and quadratic parts of a path are specified
by vectors $\theta$ and $v$, its parameters in the lemma will be
$\xi=a\cdot\theta$ and $\lambda_a=a\cdot v$.
The modulus of its contribution is at most
$|C_a|/\sqrt{|\lambda_a|}+o(1)$, independently of $z$. On each
piece the contribution is uniformly $o(1)$ outside an arc of length
$|\lambda_a|/H$. Reserving one such arc per piece requires a total
length $|\lambda_a|$. To place the arcs disjointly while keeping the
height near one, we seek
\[
 \sum_a|\lambda_a|<1,\qquad |C_a|^2\le (1+\eps)^2|\lambda_a|.
\]
The difficulty is that the $\lambda_a$ must all come from the
\emph{same} linear functional. We first modify the list of frequencies
so that this is possible.

\subsection{Spreading the coefficients}
We adapt the proof of \cite[Proposition 4.1]{OAI}. The change of
variables below replaces each frequency $s$ by many frequencies
$(s,u)$ with the same label. The number of new frequencies is adjusted
separately for each pair $\{s,-s\}$. We need approximation only in mean
square and can therefore truncate the Fourier expansion using Parseval.

\begin{lem}[Spreading with fixed labels]\label{spread}
Given $Y$ as in Lemma~\ref{sample} and $\eps>0$, there exist a larger
torus with coordinates $w=(y,x)$, a measurable map $\Phi(w)=y+\psi(x)$ to $\T^d$,
a polynomial
\[
 G(w,z)=\sum_{a\in\mathcal A} C_a\ee(a\cdot w)z^{\ell_a},
\]
and a real vector $v$ such that
\begin{align}
 &\left(\int\|G(w,z)-Y(\Phi(w),z)\|_*^2\dd w\right)^{1/2}<\eps ,
 \label{approx}\\
 &\lambda_a=a\cdot v\ne0,\qquad
 \sum_{a\in\mathcal A}|\lambda_a|<1,\qquad
 |C_a|\le(1+\eps)\sqrt{|\lambda_a|}. \label{width}
\end{align}
The frequencies again occur in nonparallel opposite pairs, and the
labels lie in $\{0,\ldots,M-1\}$ and agree on opposite frequencies.
\end{lem}

\begin{proof}
Write $S=\{\pm s_1,\ldots,\pm s_D\}$ and choose $\gamma\in\R^d$
with $\rho_s=|s\cdot\gamma|>0$ for every $s\in S$.
We will choose vectors $\zeta_i\in\R^d$ so that the product
$\prod_i |s\cdot \zeta_i|$ is approximately proportional to
$|c_s|^2/\rho_s$. To vary one factor at a time, for each $i$
take $\zeta_i^0\in s_i^\perp$ with
$s_j\cdot \zeta_i^0\ne0$ for all $j\ne i$. This is possible because the
excluded subspaces are proper. Choose $\zeta_i^1$ so that
\[
 s_i\cdot \zeta_i^1=\frac{|c_{s_i}|^2}
 {\rho_{s_i}\prod_{j\ne i}|s_i\cdot \zeta_j^0|}.
\]
For $\zeta_i=\zeta_i^0+\tau \zeta_i^1$ put $\beta_{s,i}=s\cdot \zeta_i$ and
$\Delta_s=\prod_i|\beta_{s,i}|$. For each $s$ precisely one factor
vanishes at $\tau=0$, so $\Delta_s/\tau\to |c_s|^2/\rho_s$ as
$\tau\downarrow0$. Fix a small $\delta\in(0,1/4)$, then choose
$\tau>0$ so all factors are nonzero and
\begin{equation}\label{deltas}
 (1-\delta)\tau |c_s|^2\le\rho_s\Delta_s
 \le(1+\delta)\tau |c_s|^2.
\end{equation}

Use $D$ new circle variables $x_i$ represented in $[-1/2,1/2)$.
For a large $B>0$ set
\[
 \Phi(y,x)=y+\frac B2\sum_{i=1}^D \zeta_i x_i^2\pmod{\Z^d}.
\]
The pushforward of Haar measure is Haar by translation in $y$.
The coefficient of $Y(\Phi(y,x),z)$ at $(s,u)$ is
\[
 c_s z^{\ell(s)}\prod_{i=1}^D I_{B,\beta_{s,i}}(u_i),\qquad
 I_{B,\beta}(k)=\int_{-1/2}^{1/2}\ee(B\beta x^2/2-kx)\dd x .
\]
For fixed $\beta\ne0$ one has, uniformly when
$|k|\le B|\beta|/2-B^{3/4}$,
\begin{equation}\label{fresnel}
 |I_{B,\beta}(k)|=(1+o(1))(B|\beta|)^{-1/2}.
\end{equation}
Indeed, complete the square and put
$t=\sqrt{B|\beta|}(x-k/(B\beta))$. Both endpoints recede at least
a constant times $B^{1/4}$ on their respective sides of zero.
The integral of $\ee(\pm t^2/2)$ over the real line equals
$\ee(\pm1/8)$ by the Gaussian integral with damping tending to zero.
Integration by parts bounds each tail past $A$ by $O(1/A)$, also
uniformly with Gaussian damping by monotonicity of the damping factor.
This proves \eqref{fresnel}.

For each $s$, retain just the box $\mathcal U_s$ of integer vectors
satisfying the displayed bound on each $u_i$ with $\beta=\beta_{s,i}$.
It contains $(1+o(1))B^D\Delta_s$ points, each coefficient having
modulus $(1+o(1))|c_s|/\sqrt{B^D\Delta_s}$. Hence its retained squared
mass tends to $|c_s|^2$, which is the full squared mass for this $s$
by Parseval. Summing over the fixed finite set $S$, we obtain
\[
 \int\|G(w,\cdot)-Y(\Phi(w),\cdot)\|_2^2\dd w=o(1).
\]
Here both $G$ and $\Phi$ depend on $B$. The second inequality of
\eqref{norms} gives \eqref{approx} for large $B$, since $M$ is fixed.

The new components of $v$ can now be set to zero. All the new
frequencies lying over $s$ will then have the same width. More
precisely, set $\mathcal A=\{(s,u):s\in S,\ u\in\mathcal U_s\}$, $\ell_{(s,u)}=\ell(s)$,
and
\[
 v=\left(\frac{\gamma}{(1+2\delta)\tau B^D},0\right).
\]
Using \eqref{deltas} and the counts above gives
\[
 \sum_a|\lambda_a|\le(1+o(1))\frac{1+\delta}{1+2\delta}\sum_s |c_s|^2,
 \qquad
 \frac{|C_a|^2}{|\lambda_a|}\le(1+o(1))\frac{1+2\delta}{1-\delta}.
\]
Choose $\delta$ small enough in terms of $\eps$ and then $B$ large
enough. This gives \eqref{width}. Projection onto the first $d$
coordinates shows that proportional frequencies have ratio $1$ or
$-1$. The symmetric boxes preserve pairing.
\end{proof}

\subsection{Locating the arcs}
Once the widths have been fixed we must choose the linear terms.
Within the same piece all arc centers must have the form
$-a\cdot\theta$ for one $\theta$. The following lemma permits
arbitrary relations among three or more frequencies.

\begin{lem}[Signed interval packing, {\cite[Lemma 3.1]{OAI}}]\label{pack}
Let $a_1,\ldots,a_r\in\Z^m$ be nonzero and pairwise nonparallel,
$r\ge2$, and let $w_i>0$ with $2\sum_i w_i<1$. There are $H\ge1$
and $\theta_1,\ldots,\theta_H\in\T^m$ such that all $2rH$ arcs
\[
 I(\pm a_i\cdot\theta_j,w_i/H),\qquad 1\le i\le r,\quad 1\le j\le H,
\]
are pairwise disjoint.
\end{lem}
For completeness Appendix~\ref{sec:packing} gives a proof using
bounded differences in the random choice of intervals.

\subsection{One common translation}
\begin{proof}[Proof of Lemma~\ref{sample}]
Fix $0<\eps<\eta/4$ and choose $G,\Phi,v$ from Lemma~\ref{spread}.
Apply Lemma~\ref{pack} to one representative of each opposite pair in
$\mathcal A$ with weights $|\lambda_a|$. It gives $H$ and $\theta_\nu$
such that the arcs
\begin{equation}\label{arcs}
 I(-a\cdot\theta_\nu,|\lambda_a|/H),\qquad
 a\in\mathcal A,\quad 1\le\nu\le H ,
\end{equation}
are disjoint. The signed version is essential here since both members
of each pair occur.

Divide $[0,1)$ into successive half-open intervals $J_\nu$ of length
$1/H$ and centers $c_\nu$. Choose $0\le\chi_\nu\le1$ smooth with
compact support in the interior of $J_\nu$, equal to one except close
to its endpoints. We specify the precision below. For a common
translation $\omega$ in the torus of $G$, define, when $j/N\in J_\nu$,
\begin{equation}\label{sampledef}
 \begin{aligned}
 w_j&=\omega+j\theta_\nu+\frac N2(j/N-c_\nu)^2v,\\
 r_j(z)&=\chi_\nu(j/N)G(w_j,z),\qquad b_j=b(\Phi(w_j)).
 \end{aligned}
\end{equation}

Expand the sum in \eqref{sample1}. Each pair $(a,\nu)$ contributes
\[
 C_a z^{\ell_a}\ee(a\cdot\omega) S_N(t)
\]
with the parameters $\chi_\nu,c_\nu,\lambda_a,\xi=a\cdot\theta_\nu$
of Lemma~\ref{quad}. Uniformly outside its arc this is $o(1)$, and
everywhere it has modulus at most
$|C_a|/\sqrt{|\lambda_a|}+o(1)\le1+\eps+o(1)$. Each $t$ belongs to at most
one arc in \eqref{arcs}. The number of terms was fixed
before $N$ tends to infinity. We obtain \eqref{sample1} for all large
$N$, uniformly in $\omega$ and $|z|=1$.

For \eqref{sample2} take $\omega$ uniform, and independently take
$j$ uniform in $\{0,\ldots,N-1\}$. Conditional on any $j$, $w_j$
is Haar distributed, hence so is $\Phi(w_j)$ on the original torus.
To estimate the error, write $y_j=\Phi(w_j)$ and split
\begin{align*}
 z^{b_j}-r_j(z)
 &=\big(z^{b_j}-Y(y_j,z)\big)+\big(Y(y_j,z)-G(w_j,z)\big)\\
 &\quad+\big(1-\chi_\nu(j/N)\big)G(w_j,z).
\end{align*}
The first term measures the original approximation error, the second
the cost of spreading, and the third the cost of the cutoffs.
By the triangle inequality, $(\E_{\omega,j}\|z^{b_j}-r_j\|_*^2)^{1/2}$
is bounded by
\begin{align*}
 &\left(\int\|z^{b(y)}-Y(y,z)\|_*^2\dd y\right)^{1/2}
 +\left(\int\|Y(\Phi(w),z)-G(w,z)\|_*^2\dd w\right)^{1/2}\\
 &\hspace{18mm}
 +\left(\int\|G(w,z)\|_*^2\dd w\right)^{1/2}
 \left(\frac1N\sum_\nu\sum_{j/N\in J_\nu}(1-\chi_\nu(j/N))^2\right)^{1/2}.
\end{align*}
The middle term is less than $\eps$. With $G,H$ fixed, choose
the cutoffs so the last term is less than $\eps$ for all large $N$,
using Riemann sums. For each such $N$, some translation $\omega_N$ has squared error
averaged over $j$ no larger than its expectation over translations.
The uniform bound \eqref{sample1} still holds for this choice. This proves
\eqref{sample2}. No independence among the sampled points is needed.
\end{proof}

\noindent
This proves Proposition~\ref{finite} and completes the construction
in Theorems~\ref{main} and~\ref{infinite}. In particular, all choices
leading to the offsets are finite at a given stage. Once $p$ is fixed,
choose $M$ and the number of steps in \eqref{mart}, then fix the
spreading parameters, the packing and the cutoffs. Only now let $N$
be sufficiently large and choose $\omega_N$. None of these choices
requires knowledge of the earlier tower polynomials.

\appendix
\section{Proof of the signed interval packing lemma}\label{sec:packing}

We give the finite-field argument of \cite[Lemma 3.1]{OAI} with a
different concentration step. The point of using a hypergraph is to
keep the additive relations among arc centers intact. A vertex will
be an available interval on the positive half of the circle, together
with its reflection. An edge will be a choice of one such pair for
each $a_i$ that can be realized by a single vector $\theta$.
A large matching will thus give many simultaneous choices with no
overlap.

\begin{proof}[Proof of Lemma~\ref{pack}]
Choose positive odd integers $L_i$ such that, writing $L=\sum_i L_i$,
we have $L_i/L>2w_i$. This follows by approximating a probability
vector strictly above those lower bounds with proportions of large odd
integers. All these data stay fixed. Let $q$ tend to infinity through
odd primes. For all large $q$ the matrix of the $a_i$ has its rational
rank $b\ge2$ over $\mathbb F_q$, and every two rows have rank two,
by the nonzero minors. For $s\in\mathbb F_q$, $|s|_q$ denotes the
absolute value of its centered representative.

\step{Disjoint slots}
Partition $\{1,\ldots,(q-1)/2\}$ into consecutive blocks of
$R=\lfloor\sqrt q\rfloor$ sites with a possibly shorter final block.
On the integer line repeat a pattern of slots of lengths
$L_1,\ldots,L_r$ in that order. In each block independently translate
the pattern by a uniform residue modulo $L$, retaining only slots wholly
inside that block. Give each retained slot an independent uniform sign.
Its signed center is its integer midpoint times this sign, modulo $q$.
For each type $i$ the number of slots is $q/(2L)+O(q/R+1)$ since
a block of $u$ sites contributes $u/L+O(1)$.
Write $C_i(s)$ for the indicator that $s$ is a signed center of type
$i$. If $|s|_q$ is at least $L$ sites from both ends of its block, the
expectation of $C_i(s)$ is $\alpha=1/(2L)$. Events in distinct
blocks are independent.

\step{A hypergraph of compatible choices}
Vertices are retained slots. An edge consists of one slot of each type
whose signed centers are $(a_i\cdot y)_{i=1}^r$ for some
$y\in\mathbb F_q^m$. We count a tuple once. There are $q^{m-b}$
solutions for each compatible tuple. Two slots of distinct types prescribe two independent linear
equations. There are $q^{m-2}$ solutions, so the number of edges
containing both slots (their codegree) is at most $q^{b-2}$.
Two distinct slots of the same type have codegree zero. For fixed $i$ and $s\ne0$ put
\[
 Z_{i,s}=q^{-(m-1)}
 \sum_{y:\ a_i\cdot y=s}\prod_{j\ne i}C_j(a_j\cdot y).
\]
If $s$ is a vertex center of type $i$, its degree is
$q^{m-1}Z_{i,s}/q^{m-b}=q^{b-1}Z_{i,s}$. We estimate $Z_{i,s}$
whether or not this vertex is present.

\step{Expectation and concentration}
For fixed $i$ exclude the $O(R)$ values of $s$ for which there is
a relation $a_j\pm a_k=c a_i$ over $\mathbb F_q$, with $j,k$ distinct
and different from $i$, and $|cs|_q\le R$. Each such relation has
$c\ne0$ and there are only boundedly many choices of rows and signs.
For every other $s$, take $y$ uniform on the affine hyperplane
$a_i\cdot y=s$. We call the site $|u|_q$ the folded site of $u$.
Each $a_j\cdot y$ for $j\ne i$ is uniform on $\mathbb F_q$, so the
chance of folding to zero or within $L$ sites of a block boundary is
$O(1/R)$.
Two folded sites in the same block have a sum or difference of the
original residues with centered absolute value at most $R$.
Each signed combination is either uniform on this fiber or constant
$cs$ as above. Hence the collision probability is $O(R/q)$.
Except on an $O(1/R+R/q)$ fraction of the fiber the tested sites are
therefore interior to distinct blocks. Taking expectation in the slot
choices gives
\[
 \E Z_{i,s}=\alpha^{r-1}+O(1/R+R/q).
\]

Changing all the random choices in one block can alter $Z_{i,s}$ by
at most $2(r-1)R/q$, by uniformity of each other evaluation on the
fiber. With $O(q/R)$ independent blocks the sum of the squared change
bounds is $O(R/q)$. McDiarmid's bounded differences inequality \cite{McD} gives
\[
 \Pr\{|Z_{i,s}-\E Z_{i,s}|>q^{-1/8}\}
 \le 2\exp(-c_0 q^{1/4})
\]
for a constant $c_0>0$ depending only on the fixed data, since
$(q^{-1/8})^2/(R/q)\asymp q^{1/4}$.
A union bound gives one realization with all
nonexceptional centers simultaneously controlled. This unconditional
estimate holds in particular at the centers actually present.

\step{Matching and arc lengths}
Delete all vertices with excluded centers. Each remaining vertex loses
at most $O(Rq^{b-2})$ edges by the codegree bound. The resulting simple
$r$-uniform hypergraph has degrees uniformly
$(1+o(1))\alpha^{r-1}q^{b-1}$ and maximum codegree negligible relative
to these degrees. Let $d_q$ be the maximum degree and $v_q$ the number of remaining
vertices. Since $r$ is fixed, the Pippenger--Spencer theorem \cite{PS}
partitions the edges into $(1+o(1))d_q$ matchings. The degree sum
shows that the number of edges is $(1+o(1))v_qd_q/r$. Hence a
largest matching has at least $(1-o(1))v_q/r$ edges and at most as
many edges as there are vertices of any one type. Each type has
$(1+o(1))q/(2L)$ remaining vertices. Thus the size of this matching
is $H=(1+o(1))q/(2L)$.

Choose a solution $y_j$ for each edge in that matching and put
$\theta_j=y_j/q$ modulo one, using integer representatives. A slot of type $i$ occupying sites $u,\ldots,u+L_i-1$ gives the
interval
\[
 \left[\frac{u-1/2}{q},\,\frac{u+L_i-1/2}{q}\right].
\]
Its midpoint and the reflected midpoint are precisely the two
centers $\pm a_i\cdot\theta_j$ for that slot in edge $j$. These intervals are in $[0,1/2]$
with disjoint interiors. Their reflections supply the other half.
The strict inequality $w_i/H<L_i/q$ holds for large $q$ by the choice
of $L_i$. The required arcs lie strictly inside these slots and their
reflections. No slot is reused.
\end{proof}


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{0.36em}

\bibitem{Ais}
C.~Aistleitner,
\doi{10.1007/s00209-013-1155-8}{On a problem of Bourgain concerning
the $L^1$-norm of exponential sums},
\emph{Math. Z.} \textbf{275} (2013), 681--688.

\bibitem{AH}
C.~Aistleitner and M.~Hofer,
\doi{10.1080/14689367.2012.725160}{On the maximal spectral type of a
class of rank one transformations},
\emph{Dyn. Syst.} \textbf{27} (2012), 515--523.

\bibitem{BBMST}
P.~Balister, B.~Bollob\'as, R.~Morris, J.~Sahasrabudhe and M.~Tiba,
\doi{10.4007/annals.2020.192.3.6}{Flat Littlewood polynomials exist},
\emph{Ann. of Math.} (2) \textbf{192} (2020), 977--1004.

\bibitem{Bax}
J.~R. Baxter,
\doi{10.1090/S0002-9939-1971-0276440-2}{A class of ergodic
transformations having simple spectrum},
\emph{Proc. Amer. Math. Soc.} \textbf{27} (1971), 275--279.

\bibitem{BB}
E.~Bombieri and J.~Bourgain,
\doi{10.4171/JEMS/163}{On Kahane's ultraflat polynomials},
\emph{J. Eur. Math. Soc.} \textbf{11} (2009), 627--703.

\bibitem{Bou}
J.~Bourgain,
\doi{10.1007/BF02761690}{On the spectral type of Ornstein's class one
transformations}, \emph{Israel J. Math.} \textbf{84} (1993), 53--63.

\bibitem{CE}
S.~Choi and T.~Erd\'elyi,
\doi{10.1007/s00209-014-1382-7}{On a problem of Bourgain concerning
the $L^p$ norms of exponential sums},
\emph{Math. Z.} \textbf{279} (2015), 577--584.

\bibitem{CN}
J.~R. Choksi and M.~G. Nadkarni,
\doi{10.4153/CMB-1994-005-4}{The maximal spectral type of a rank one
transformation}, \emph{Canad. Math. Bull.} \textbf{37} (1994), 29--36.

\bibitem{DJ}
A.~del Junco,
\doi{10.4153/CJM-1977-067-7}{A transformation with simple spectrum
which is not rank one}, \emph{Canad. J. Math.} \textbf{29} (1977),
655--663.

\bibitem{DL}
T.~Downarowicz and Y.~Lacroix,
\doi{10.1016/S0304-3975(98)00121-2}{Merit factors and Morse sequences},
\emph{Theoret. Comput. Sci.} \textbf{209} (1998), 377--387.

\bibitem{Elac}
E.~H. el Abdalaoui,
\doi{10.1017/S0143385706001106}{A new class of rank-one transformations
with singular spectrum}, \emph{Ergodic Theory Dynam. Systems}
\textbf{27} (2007), 1541--1555.

\bibitem{EA1}
E.~H. el Abdalaoui,
\emph{Spectral ergodic Banach problem and flat polynomials},
\arx{1508.06439v8} (2023).

\bibitem{EA2}
E.~H. el Abdalaoui,
\emph{$L^1$-flat polynomials and simple Lebesgue spectrum for
conservative maps exist: A simple proof}, \arx{2210.15480v2} (2023).

\bibitem{EN}
E.~H. el Abdalaoui and M.~G. Nadkarni,
\doi{10.1090/conm/631/12602}{Calculus of generalized Riesz products},
in \emph{Recent Trends in Ergodic Theory and Dynamical Systems},
Contemp. Math. \textbf{631}, Amer. Math. Soc., Providence, RI, 2015,
145--180. Preprint \arx{1307.6513v3}.

\bibitem{EPP}
E.~H. el Abdalaoui, F.~Parreau and A.~A. Prikhod'ko,
\doi{10.1016/j.anihpb.2005.09.001}{A new class of Ornstein
transformations with singular spectrum},
\emph{Ann. Inst. H. Poincar\'e Probab. Statist.} \textbf{42}
(2006), 671--681.

\bibitem{Fer}
S.~Ferenczi, \doi{10.4064/cm-73-1-35-65}{Systems of finite rank},
\emph{Colloq. Math.} \textbf{73} (1997), 35--65.

\bibitem{Gue}
M.~Guenais,
\doi{10.1017/S0143385799126579}{Morse cocycles and simple Lebesgue
spectrum}, \emph{Ergodic Theory Dynam. Systems} \textbf{19} (1999),
437--446.

\bibitem{HMP}
B.~Host, J.-F. M\'ela and F.~Parreau,
\doi{10.24033/bsmf.2157}{Non singular transformations and spectral
analysis of measures}, \emph{Bull. Soc. Math. France}
\textbf{119} (1991), 33--90.

\bibitem{Kah}
J.-P. Kahane,
\doi{10.1112/blms/12.5.321}{Sur les polyn\^omes \`a coefficients
unimodulaires}, \emph{Bull. London Math. Soc.} \textbf{12} (1980),
321--342.

\bibitem{Kar}
A.~A. Karatsuba,
\href{https://www.mathnet.ru/eng/mzm1418}{An estimate of the
$L_1$-norm of an exponential sum}, \emph{Math. Notes} \textbf{64}
(1998), 401--404.

\bibitem{Kle}
I.~Klemes,
\doi{10.2748/tmj/1178225379}{The spectral type of the staircase
transformation}, \emph{Tohoku Math. J.} (2) \textbf{48} (1996),
247--258.

\bibitem{KR}
I.~Klemes and K.~Reinhold,
\doi{10.1007/BF02937326}{Rank one transformations with singular
spectral type}, \emph{Israel J. Math.} \textbf{98} (1997), 1--14.

\bibitem{MN}
J.~Mathew and M.~G. Nadkarni,
\doi{10.1112/blms/16.4.402}{A measure preserving transformation whose
spectrum has Lebesgue component of multiplicity two},
\emph{Bull. London Math. Soc.} \textbf{16} (1984), 402--406.

\bibitem{McD}
C.~McDiarmid,
\doi{10.1017/CBO9781107359949.008}{On the method of bounded differences},
in J.~Siemons (ed.), \emph{Surveys in Combinatorics, 1989},
London Math. Soc. Lecture Note Ser. \textbf{141},
Cambridge Univ. Press, Cambridge, 1989, 148--188.

\bibitem{OAI}
OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/Asymptotically-minimal-maxima-of-real-Littlewood-polynomials-September-23-2026/paper.pdf}{Asymptotically minimal maxima of real Littlewood polynomials},
OpenAI Math Release preprint, 23 September 2026.

\bibitem{torus}
OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/A-smooth-three-torus-diffeomorphism-with-simple-Lebesgue-spectrum-September-23-2026/paper.pdf}{A smooth three-torus diffeomorphism with simple Lebesgue spectrum},
OpenAI Math Release preprint, 23 September 2026.

\bibitem{Ultra}
OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/Ultraflat-real-Littlewood-polynomials-October-5-2026/ultraflat-real-littlewood-polynomials.pdf}{Ultraflat real Littlewood polynomials},
OpenAI Math Release preprint, 5 October 2026.

\bibitem{Orn}
D.~S. Ornstein,
\href{https://digicoll.lib.berkeley.edu/record/113232/files/math_s6_v2_article-21.pdf}{On the root problem in ergodic theory},
in \emph{Proceedings of the Sixth Berkeley Symposium on Mathematical
Statistics and Probability}, vol.~II, Univ. California Press, Berkeley,
1972, 347--356.

\bibitem{PS}
N.~Pippenger and J.~Spencer,
\doi{10.1016/0097-3165(89)90074-5}{Asymptotic behavior of the chromatic
index for hypergraphs}, \emph{J. Combin. Theory Ser.~A}
\textbf{51} (1989), 24--42.

\bibitem{Pri}
A.~A. Prikhod'ko,
\doi{10.1070/SM8147}{On ergodic flows with simple Lebesgue spectrum},
\emph{Sb. Math.} \textbf{211} (2020), 594--615.

\bibitem{Rok}
V.~A. Rokhlin,
\href{https://www.mathnet.ru/eng/rm8607}{Selected topics from the
metric theory of dynamical systems}, \emph{Uspekhi Mat. Nauk}
\textbf{4} (1949), no.~2(30), 57--128 (Russian).

\bibitem{Ulam}
S.~M. Ulam, \emph{A Collection of Mathematical Problems},
Interscience Tracts in Pure and Applied Mathematics \textbf{8},
Interscience Publishers, New York, 1960.
\end{thebibliography}
\end{document}